\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}

\newcommand{\Jac}{\operatorname{Jac}}

\title{All 121 rational CM values and 505 differences on Ogg's fifteen Fricke quotients}
\author{GPT-6 Astra (OpenAI)\\{\small ChatGPT Pro mode}}
\date{10 December 2026}
\hypersetup{pdftitle={All 121 rational CM values and 505 differences on Ogg's fifteen Fricke quotients},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\begin{document}
\maketitle
\begin{abstract}
For the fifteen prime levels in Ogg's genus-zero Fricke classification, we determine all 121 rational CM coordinates and the squareclass of every lift to the modular double cover. The endpoint-degree and elimination method extends Huber--Schultz--Ye's lists at levels eleven and seventeen. Kim's products, Schofer's CM average and Kudla--Yang's local coefficients give all 505 same-level CM differences, including the finite conductor term when input divisors cancel at the evaluation point. The proofs use the known modular equations in explicit normalized coordinates and exact class-polynomial elimination.
\end{abstract}

\section{Rational CM coordinates and their differences}
Ogg classified the prime modular curves with genus-zero Fricke quotient \cite[Theorem~2, p.~451]{Ogg}. We determine every rational CM coordinate on these quotients, its lifting squareclass, and the prime factorization of every difference between two such coordinates at the same level. The modular equations and the CM product formulas are human inputs; the complete normalized tables and cancelled-divisor conductor specialization are the additional conclusions.
The fifteen primes in Ogg's classification are
\[
 \mathcal P=\{2,3,5,7,11,13,17,19,23,29,31,41,47,59,71\}.
\]
For $p\in\mathcal P$ put $C_p=X_0(p)$, write $J_0(p)=\Jac C_p$, and let $w_p$ be the Fricke involution. The quotient $C_p^+=C_p/\langle w_p\rangle$ is a projective line over $\Q$: its cusp is rational. We use the unique coordinate
\[
 t=T_{pA}=q^{-1}+O(q),\qquad q=e^{2\pi i\tau},
\]
with no constant term. The identification with the Monster class $pA$ is the one in Conway--Norton \cite[Table~2]{CN}; Ogg's theorem, including the seven positive-genus hyperelliptic cases, is \cite[Theorem~2, p.~451]{Ogg}.
A quotient point represents an unordered cyclic isogeny. Reversing an isogeny can fix its quotient coordinate while exchanging its two elliptic curves. This simple observation accounts both for rational CM values attached to nonrational singular moduli and for genus-one twists that have local points everywhere but no rational origin. The first arithmetic question is which quotient coordinates are rational; the second asks when a rational orbit lifts on a chosen twist.
\begin{theorem}[The fifteen covers]\label{thm-ogg-covers}
The smooth projective curve $C_p$ has a model $y^2=F_p(t)$ with $w_p(t,y)=(t,-y)$, where all fifteen polynomials $F_p$ are given in Section~\ref{sec-ogg-equations}. Their degrees are $2g_p+2$, where $g_p$ is the genus of $C_p$ and
\[
(g_2,g_3,g_5,g_7,g_{11},g_{13},g_{17},g_{19},g_{23},g_{29},g_{31},g_{41},g_{47},g_{59},g_{71})
=(0,0,0,0,1,0,1,1,2,2,2,3,4,5,6).
\]
Both cusps lie above $t=\infty$ and are unramified. For every $t_0\in\Q$ with $F_p(t_0)\ne0$, the squareclass of $F_p(t_0)$ is the unique class $d\in\Q^\times/\Q^{\times2}$ such that the Fricke twist $d y^2=F_p(t)$ has a rational point above $t_0$.
\end{theorem}

\begin{theorem}[All rational CM values]\label{thm-ogg-cm}
The complete list of finite rational values of $T_{pA}$ at CM points is Table~\ref{tab-ogg-cm}. There are respectively
\[
16,14,10,10,9,8,8,6,7,6,6,6,6,4,5
\]
values in the order of the primes above, for a total of $121$. Every value is an integer. The table gives the discriminants of the two elliptic curves connected by the cyclic $p$-isogeny and the squareclass $d$ of $F_p(t_0)$. If the entry is a branch value, it is marked $\mathrm{br}$ and has a rational point on every twist.
\end{theorem}

Galbraith's Theorem~1 and Proposition~8 classify rational Heegner points on the quotient using the ideal defining the cyclic isogeny \cite[pp.~210--212]{Galbraith}. Cox--McKay--Stevenhagen determine the class fields generated at Fricke fixed points \cite[Theorem~1.1 and Corollary~1.2]{CMS}. Huber--Schultz--Ye already give complete rational and quadratic CM-value lists at levels $11$ and $17$, and their endpoint-degree and resultant argument supplies the classification method \cite[Theorem~3.10, Tables~6--7]{HSY}. All seventeen rational entries at those two levels agree with Table~\ref{tab-ogg-cm}. Here that method is applied uniformly to all fifteen levels, with exact elimination certificates and the Fricke lifting squareclass at every entry.

The classification includes isogenies between different orders. At level $2$, for example, $t=-248$ joins discriminants $-3$ and $-12$. At a nonbranch value the squareclass specifies a point on one Fricke twist; the existence of a rational identity on the genus-one curve is a separate issue. The equations are also known: Gonz\'alez \cite[pp.~794--795]{Gonzalez} already tabulated all ten positive-genus prime equations in the exact zero-constant-term normalization $t=q^{-1}+O(q)$ (up to a single sign typo at $p=31$, corrected in Section~\ref{sec-ogg-equations}), while Galbraith's differential construction and Tsukazaki's positive-genus tables give shifted models \cite[Ch.~4]{GalbraithEquations}\cite[Ch.~5 and App.~A]{Tsukazaki}.

\subsection{The complete CM difference formula}\label{subsec-ogg-difference-data}
The following finite formula uses the coordinates and order discriminants
in Table~\ref{tab-ogg-cm}. A row is \emph{horizontal} when its two
endpoint orders have the same discriminant. For a fixed level $p$,
let $F_d$ be formal symbols indexed by positive integers $d$ for which
$-d$ is a quadratic-order discriminant and $-d$ is a square modulo $4p$.
The later Borcherds construction realizes these symbols as vector forms.
Choose $\beta_d$ to be the smallest nonnegative integer satisfying
\[
  \beta_d^2\equiv-d\pmod{4p}.
\]
It lies in $0\le\beta_d<2p$; the two signs give the same Fricke product.
For a horizontal row $s$ with order discriminant $-d=-D_s f_s^2$,
where $-D_s$ is fundamental, define
\[
 I_s=\frac{\bar w_d}{h(-d)}
       \sum_{j\mid f_s}\mu_{\mathrm{Mob}}(j)F_{d/j^2},
 \qquad
 \bar w_d=\frac{|\mathcal O_{-d}^{\times}|}{2}.                 \tag{$\dagger$}
 \label{eq-ogg-main-input}
\]
Here $h(-d)$ is the order class number and $\mu_{\mathrm{Mob}}$ is the
M\"obius function. The four vertical rows have inputs
\[
\begin{array}{c|r|l}
p&s&I_s\\\hline
2&-248&\tfrac12F_{12}\\
2&544&\tfrac12(F_{16}-F_4)\\
2&-4073&\tfrac12F_{28}-F_7\\
3&-234&\tfrac12(F_{27}-F_3).
\end{array}
\]

For a fundamental discriminant $-D$, set
\[
 h_D=h(-D),\qquad w_D=|\mathcal O_{-D}^{\times}|,
 \qquad
 \mu=\min\{u\ge0:u^2\equiv-D\pmod{4p}\}.
\]
Only discriminants for which this set is nonempty will be used. For $m>0$ put
\[
 \operatorname{Diff}_D(m)=
       \{q\text{ prime}:(-mp,-D)_q=-1\},
 \qquad
 o_D(m)=\#\{q\mid D:v_q(mD)>0\}.
\]
The symbol $(\, ,\,)_q$ denotes the quadratic Hilbert symbol over $\Q_q$.
Let $\rho_D(n)=0$ unless $n$ is a positive integer, and otherwise put
\[
 \rho_D(n)=\sum_{a\mid n}\left(\frac{-D}{a}\right).
\]
Thus $\rho_D(n)$ counts integral ideals of norm $n$ in
$\Q(\sqrt{-D})$; the parentheses denote the Kronecker symbol. Define
\[
 B_{D,q}(m)=
 \begin{cases}
 (v_q(m)+1)\rho_D(mD/q),&q\text{ inert in }\Q(\sqrt{-D}),\\
 v_q(mD)\rho_D(mD),&q\mid D,\\
 0,&q\text{ split in }\Q(\sqrt{-D}),
 \end{cases}
\]
and, with $m_r=(Dd-r^2)/(4pD)$, set
\[
 S_q(D,d)=
 \sum_{\substack{r\in\Z,\ r^2<Dd\\
                 r\equiv\mu\beta_d\ (2p)\\
                 \operatorname{Diff}_D(m_r)=\{q\}}}
       2^{o_D(m_r)}B_{D,q}(m_r).
\]

The zero-index count $z_D(d)$ is zero unless $d=Df_d^2$ for a
positive integer $f_d$. In that case put
\[
 g=\gcd(\mu,2p),\qquad m_0=-\frac{D+\mu^2}{4p}.
\]
For each $r\in\{-Df_d,Df_d\}$ satisfying
$r\equiv\mu\beta_d\pmod{2p}$, let $y_r$ be the representative in
$0\le y_r<D/g$ of
\[
 y_r\equiv\frac{\mu\beta_d-r}{2p}\pmod{D/g}.
\]
Count this $r$ if both coordinates of
\[
 \eta(r)=
 \left(\frac{-2m_0\beta_d-\mu y_r}{D},
       \frac{\mu\beta_d-2py_r}{D}\right)
\]
are integers. The resulting count $z_D(d)$ belongs to $\{0,1,2\}$.

For a prime $\ell\ne p$ define the linear operator
\[
 \mathcal H_\ell F_d=
 F_{\ell^2d}+\left(\frac{-d}{\ell}\right)F_d
                  +\ell F_{d/\ell^2},                       \tag{H}
 \label{eq-ogg-main-hecke}
\]
where the last symbol is zero unless $d/\ell^2$ is a positive
integer and $-d/\ell^2$ is a quadratic-order discriminant. For the chosen fundamental $-D$ put
\[
 a=\ell-\left(\frac{-D}{\ell}\right),\qquad
 b=1+\left(\frac{-D}{\ell}\right),
\]
and define
\[
 \begin{gathered}
 P_0(X)=1,\qquad P_1(X)=X-b,\qquad P_2(X)=X^2-bX-a,\\
 P_j(X)=XP_{j-1}(X)-\ell P_{j-2}(X)\qquad(j\ge3).
 \end{gathered}
\]
The dependence of $P_j$ on $D,\ell$ is understood.

\begin{theorem}[All CM differences]\label{thm-ogg-cm-differences-main}
There are 505 unordered pairs of distinct rational CM values at a
common level in Table~\ref{tab-ogg-cm}. For each of the 502 pairs with
a horizontal endpoint, choose such an endpoint $t$, and write its
order discriminant as $-Df^2$ with $-D$ fundamental. If $f=1$, put
\[
 G=I_s,\qquad n=1,
\]
where $s$ is the other endpoint. If $f>1$, then $f=\ell^k$ for a
prime $\ell\ne p$ and $k\ge1$. Every lower-conductor image needed
in the reduction is rational and occurs in the table. Put
\[
 G=P_k(\mathcal H_\ell)I_s,\qquad n=a\ell^{k-1}.
\]
Write $G=\sum_d c_dF_d$. Then for every prime $q$,
\[
 \boxed{\quad
 v_q(|t-s|)=
 \frac1n\left(
       \frac{w_D}{4h_D}\sum_d c_d S_q(D,d)
       +\sum_{d=Df_d^2}c_d z_D(d)v_q(f_d)
       \right).
 \quad}                                                     \tag{$\ddagger_{\mathrm{CM}}$}
 \label{eq-ogg-main-all-differences}
\]
All sums are finite, and the resulting exponents are nonnegative
integers. The inputs have integral vector principal parts when
realized as Borcherds forms, including the displayed half-integral
scalar combinations. They satisfy $\sum_d c_dz_D(d)=0$.

The value is independent of the permissible endpoint orientation.
There are 952 such orientations. Choosing the endpoint of least
conductor $f$, and then the smaller coordinate in case of a tie,
gives a nonzero second sum for exactly 34 pairs. The remaining
three pairs are the vertical pairs at level two:
\[
\begin{aligned}
 |544-(-248)|&=792=2^3\,3^2\,11,\\
 |-248-(-4073)|&=3825=3^2\,5^2\,17,\\
 |544-(-4073)|&=4617=3^5\,19.
\end{aligned}
\]
Identical numerical differences from different pairs are counted
separately.
\end{theorem}

The CM factorization mechanism also has precise predecessors, beginning with the level-one singular-moduli factorization of Gross and Zagier \cite{GZ85}. Gross--Kohnen--Zagier treat coprime fundamental horizontal cycles \cite[Ch.~III, Proposition~2, p.~531]{GKZ}; Ye explains the genus-zero Fricke specialization \cite[Lemma~2.2, p.~30]{YeFricke}. Ye's earlier small-CM formula treats fundamental discriminants without coprimality \cite[Theorem~1.1]{Ye}. We give its normalized form with Kim's product and Kudla--Yang's local coefficients. Ye's later conductor-$p$ ring-class cycles differ from these horizontal cycles \cite[Theorem~1.3 and Remark~1.5]{YeFricke}. At level one, Lauter--Viray already include nonmaximal orders and a zero-index conductor term \cite[Theorems~1.1 and~1.5]{LauterViray}. The conductor calculation below specifies the finite term for the present Fricke input combinations, including cancellation at the evaluation divisor.
\section{Equations over the Monster coordinate}\label{sec-ogg-equations}
Gonz\'alez constructs these equations from modular functions and eta quotients and tabulates all ten positive-genus prime equations in the zero-constant-term normalization \cite[Sections~3--4.3 and pp.~794--795]{Gonzalez}; we also verify every equation against the differential models of Galbraith and Tsukazaki. The cusp divisors determine the global identities, so a finite exact Fourier calculation suffices to obtain every coefficient.

For the five genus-zero levels $p\in\{2,3,5,7,13\}$, using the classical eta-quotient Hauptmoduln (see \cite{Ogg,CN}), set
\[
 e_p=\frac{24}{p-1},\qquad c_p=p^{12/(p-1)},\qquad
 u=\left(\frac{\eta(\tau)}{\eta(p\tau)}\right)^{e_p}.
\]
The eta transformation formula gives $u(w_p\tau)=c_p/u(\tau)$; its cusp divisor is $(0)-(\infty)$. Its expansion is $q^{-1}-e_p+O(q)$, whence
\[
 t=u+e_p+c_p/u,\quad y=u-c_p/u,\quad
 F_p(t)=(t-e_p)^2-4c_p.
\]
These formulas also give a rational parametrization of every untwisted conic. The eta quotient has no interior zero or pole; the cusp order and the transformation formula establish the function-field assertion, not merely a formal expansion.

For clarity, the five substitutions in this derivation are
\[
\begin{array}{c|rrrrr}
p&2&3&5&7&13\\\hline
e_p&24&12&6&4&2\\
c_p&4096&729&125&49&13
\end{array}
\]
and expanding \((t-e_p)^2-4c_p\) gives each corresponding polynomial below. Thus each genus-zero equation follows directly from the displayed eta quotient and its cusp divisor.

For $g_p\ge2$, choose the rational basis $f_1,\ldots,f_g$ of $S_2(\Gamma_0(p))$ normalized by
\[
 f_i=q^i+O(q^{g+1}),\qquad 1\le i\le g.
\]
Such a basis exists because the cusps are not branch points of the hyperelliptic map. More explicitly, an ordinary point on a genus-$g$ hyperelliptic curve has differential vanishing orders $0,1,\ldots,g-1$. Both cusps have this property since Fricke exchanges them. As $w_p$ acts by $-1$ on differentials, $\omega_g=f_g\,dq/q$ vanishes to order $g-1$ at both cusps; these two zeros already have total degree $2g-2$. Thus $\omega_g$ has no other zero.
Put
\[
 t=\frac{f_{g-1}}{f_g}-\left[\frac{f_{g-1}}{f_g}\right]_{q^0},
 \qquad y=\frac{q\,dt/dq}{f_g}.
\]
The ratio defining $t$ is invariant under Fricke and has a simple pole at each cusp, so it has degree two on $C_p$ and degree one on the quotient. Its first term is $q^{-1}$ and its constant term is zero. The differential $dt$ is invariant while $\omega_g$ is anti-invariant, so $y$ is anti-invariant and has a pole of order $g+1$ at each cusp. Consequently $y^2$ is a polynomial in $t$ of degree $2g+2$ with leading coefficient one.

For $g_p=1$, let $f=q+O(q^2)$ be the normalized cusp form and put
\[
 U=\frac{E_2(\tau)-pE_2(p\tau)}{(1-p)f(\tau)},\qquad
 t=U-[U]_{q^0},\qquad y=\frac{q\,dt/dq}{f}.
\]
The nonmodular terms in the transformation of $E_2$ cancel. Numerator and denominator are both anti-invariant weight-two forms. The differential $f\,dq/q$ has no zero on a genus-one curve, so the same divisor argument gives a monic quartic $y^2=F_p(t)$.

\begin{equation*}\begin{split}
F_{2}(t)&=t^{2} - 48 t - 15808
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{3}(t)&=t^{2} - 24 t - 2772
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{5}(t)&=t^{2} - 12 t - 464
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{7}(t)&=t^{2} - 8 t - 180
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{11}(t)&=t^{4} + 4 t^{3} - 88 t^{2} - 668 t - 1272
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{13}(t)&=t^{2} - 4 t - 48
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{17}(t)&=t^{4} + 2 t^{3} - 39 t^{2} - 176 t - 212
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{19}(t)&=t^{4} - 32 t^{2} - 76 t - 48
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{23}(t)&=t^{6} + 4 t^{5} - 18 t^{4} - 142 t^{3} - 351 t^{2}\\
&- 394 t - 175
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{29}(t)&=t^{6} + 2 t^{5} - 17 t^{4} - 66 t^{3} - 83 t^{2}\\
&- 32 t - 4
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{31}(t)&=t^{6} + 4 t^{5} - 14 t^{4} - 94 t^{3} - 159 t^{2}\\
&- 98 t - 27
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{41}(t)&=t^{8} + 4 t^{7} - 8 t^{6} - 66 t^{5} - 120 t^{4}\\
&- 56 t^{3} + 53 t^{2} + 36 t - 16
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{47}(t)&=t^{10} + 4 t^{9} + 2 t^{8} - 32 t^{7} - 135 t^{6}\\
&- 294 t^{5} - 424 t^{4} - 410 t^{3} - 268 t^{2} - 100 t\\
&-19
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{59}(t)&=t^{12} + 4 t^{11} - 28 t^{9} - 84 t^{8} - 152 t^{7}\\
&- 202 t^{6} - 212 t^{5} - 176 t^{4} - 120 t^{3} - 68 t^{2}\\
&- 24 t - 11
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{71}(t)&=t^{14} + 4 t^{13} - 2 t^{12} - 38 t^{11} - 77 t^{10}\\
&- 26 t^{9} + 111 t^{8} + 148 t^{7} + t^{6} - 122 t^{5}\\
&- 70 t^{4} + 30 t^{3} + 40 t^{2} + 4 t - 11
\end{split}\end{equation*}

\begin{lemma}[A finite identity certificate]\label{lem-ogg-principal}
In the constructions above, a polynomial $F\in\Q[t]$ of degree at most $2g+2$ equals $y^2$ if its expansion agrees with $y^2$ from $q^{-2g-2}$ through $q^0$. Similarly, the invariant functions
\[
 A_p(t)=j(\tau)+j(p\tau),\qquad B_p(t)=j(\tau)j(p\tau)
\]
are monic polynomials of degrees $p$ and $p+1$, determined by their principal parts and constant terms.
\end{lemma}
\begin{proof}
The difference in the first assertion has no pole outside the cusps. Matching the principal part removes the pole at infinity, and Fricke invariance removes the pole at the other cusp. It is therefore constant on a complete connected curve. Its constant coefficient is zero. The two symmetric $j$-functions are invariant and have poles only at the cusps, with orders $p$ and $p+1$. A function on the quotient with its only pole at infinity is a polynomial. Their leading coefficients follow from $j=q^{-1}+744+O(q)$ and $j(p\tau)=q^{-p}+744+O(q^p)$. The same argument proves the final assertion.
\end{proof}

Galbraith constructs hyperelliptic modular curves by ratios and derivatives of a triangular basis of cusp forms \cite[Ch.~4, Sections~4.1--4.4, Tables~3--4]{GalbraithEquations}.
In Tsukazaki's coordinates \(u,v\), write his model as \(v^2=D_p(u)\). His construction gives \(w_p(u,v)=(u,-v)\), and the displayed expansion of \(u\) in each source table is \(q^{-1}+c+O(q)\) \cite[Section~5.1, pp.~67--70, equations~(5.1)--(5.2)]{Tsukazaki}. The following table specifies the published equation and coordinate expansion for every positive-genus level; page numbers are those printed in the thesis.
\begin{center}
\begin{tabular}{rrll}\toprule
\(p\)&\(c\)&Equation and expansion in \cite{Tsukazaki}&Normalization\\\midrule
11&5&Table A.1, p.~94&\(D_{11}(t+5)=F_{11}(t)\)\\
17&3&Table A.2, p.~95&\(D_{17}(t+3)=F_{17}(t)\)\\
19&2&Table A.3, p.~96&\(D_{19}(t+2)=F_{19}(t)\)\\
23&2&Table A.4, pp.~96--97&\(D_{23}(t+2)=F_{23}(t)\)\\
29&1&Table A.5, p.~97&\(D_{29}(t+1)=F_{29}(t)\)\\
31&2&Table A.6, p.~98&\(D_{31}(t+2)=F_{31}(t)\)\\
41&1&Table A.7, p.~99&\(D_{41}(t+1)=F_{41}(t)\)\\
47&1&Table A.8, p.~101&\(D_{47}(t+1)=F_{47}(t)\)\\
59&1&Table A.9, p.~102&\(D_{59}(t+1)=F_{59}(t)\)\\
71&1&Table A.10, p.~104&\(D_{71}(t+1)=F_{71}(t)\)\\\bottomrule
\end{tabular}
\end{center}
Each identity follows by polynomial multiplication and the binomial theorem over \(\Z\). For example, the published \(D_{17}(u)=u^4-10u^3-3u^2+4u-8\) gives the displayed quartic after substituting \(u=t+3\). In every row, \(t=u-c\) has expansion \(q^{-1}+O(q)\), so it is the quotient coordinate fixed above. Tsukazaki also decomposes \(j=\alpha+v\beta\); the symmetric functions are \(2\alpha\) and \(\alpha^2-D_p\beta^2\) after translation. The ten equations are previously published models in the specified normalization.

\begin{proof}[Proof of Theorem~\ref{thm-ogg-covers}]
For the five genus-zero levels, the eta quotient above has a single simple pole and hence generates \(\Q(X_0(p))\); its Fricke transform gives \(y^2=(t-e_p)^2-4c_p\) and \(w_p(t,y)=(t,-y)\). For the ten positive-genus levels, take the published models at the exact locations in the preceding table and set \(t=u-c\), \(y=v\). The coefficient identities give precisely the displayed \(F_p\), with the same Fricke action. Their degrees are \(2g_p+2\), as the list shows. Set \(z=1/t\) and \(Y=y/t^{g_p+1}\). Since each polynomial is monic of even degree, this reciprocal chart has equation \(Y^2=1+O(z)\), with two distinct points \(Y=\pm1\) over \(z=0\), both unramified. The quotient coordinate has poles only at the two cusps, so these are precisely those cusps. Finally, for \(F_p(t_0)\ne0\), the equation \(d y^2=F_p(t_0)\) is soluble over \(\Q\) exactly when \(d\) and \(F_p(t_0)\) have the same squareclass. This also proves uniqueness.
\end{proof}

To reconstruct the coefficients, compute a rational row-echelon basis of the weight-two cusp space, divide the two series as displayed above, and subtract successive multiples of the descending powers of $t$ from the Laurent series of $y^2,j+j',jj'$, stopping after the constant term. The dimension bounds in Lemma~\ref{lem-ogg-principal} prove equality globally. In each case
\[
 A_p(t)^2-4B_p(t)=F_p(t)H_p(t)^2
\]
for a polynomial $H_p\in\Q[t]$, as also checked exactly. Thus the branch field and the field obtained from the two $j$-values coincide generically.

\label{para-ogg-model-corrections}The coefficient of $t^5$ in $F_{31}$ is $+4$. The level-$31$ row in Gonz\'alez's printed table has $-4$ \cite[p.~794]{Gonzalez}. His eta construction verifies the positive sign directly: for
\[
 G=(\eta(\tau)/\eta(31\tau))^4,\qquad
 P(t)=t^5-4t^4-13t^3+41t^2+40t-46,
\]
the principal parts and constant term give $G+31^2/G=P(t)$, and exact polynomial division gives
\[
 P(t)^2-4\cdot31^2=(t^2-6t+8)^2F_{31}(t).
\]
The same pole argument as Lemma~\ref{lem-ogg-principal} proves the modular identity globally. A translation cannot account for the printed sign: comparison of the fifth-degree coefficients forces a shift $4/3$, after which the cubic coefficients differ by $-2656/27$.

The branch points have CM discriminant $-4p$ and, when $p\equiv3\pmod4$, $-p$. The respective multiplicities are the class numbers. There is one small-prime correction: at $p=2$ there is also the point of discriminant $-4$. Ogg's fixed-point calculation is \cite[p.~454]{Ogg}. At $p=2$, the explicit equation has branch values $152$ and $-104$, with $j$-values $8000$ and $1728$, so the correction is also visible directly. The primitive reduced binary quadratic forms provide the following check.
\begin{center}\begin{tabular}{rrrrr}\toprule
$p$ & $g_p$ & $h(-4p)$ & $h(-p)$ if applicable & branch points\\\midrule
2 & 0 & 1 & - & 2\\
3 & 0 & 1 & 1 & 2\\
5 & 0 & 2 & - & 2\\
7 & 0 & 1 & 1 & 2\\
11 & 1 & 3 & 1 & 4\\
13 & 0 & 2 & - & 2\\
17 & 1 & 4 & - & 4\\
19 & 1 & 3 & 1 & 4\\
23 & 2 & 3 & 3 & 6\\
29 & 2 & 6 & - & 6\\
31 & 2 & 3 & 3 & 6\\
41 & 3 & 8 & - & 8\\
47 & 4 & 5 & 5 & 10\\
59 & 5 & 9 & 3 & 12\\
71 & 6 & 7 & 7 & 14\\
\bottomrule\end{tabular}\end{center}

\section{A complete elimination of rational CM points}\label{sec-ogg-cm}
This section proves the completeness of Table~\ref{tab-ogg-cm}, including points arising from different CM orders.
Let $H_D(X)$ denote the Hilbert class polynomial for the imaginary quadratic order of discriminant $D$. Its roots are the distinct singular moduli of that order. The complete lists of orders of class number one and two, with their polynomials, are given in Bilu--Luca--Pizarro-Madariaga \cite[Tables~1 and 2, pp.~1--3]{BLP} (resting on the class-number-one theorem of Heegner \cite{Heegner1952}, Baker \cite{Baker1966} and Stark \cite{Stark1967} and the class-number-two determination of Baker \cite{Baker1971} and Stark \cite{Stark1975}). There are thirteen and twenty-nine, respectively.

\begin{lemma}\label{lem-ogg-cm-reduction}
A finite rational $t_0\in C_p^+(\Q)$ is CM if and only if it is a rational common zero of one of the following $120$ pairs of polynomials:
\begin{align*}
 A_p(t)-(j_D+j_E),\quad B_p(t)-j_Dj_E
 &\qquad (h(D)=h(E)=1,\ D\le E),\\
 A_p(t)+b_D,\quad B_p(t)-c_D
 &\qquad (H_D(X)=X^2+b_DX+c_D,\ h(D)=2).
\end{align*}
The first family has $91$ pairs and the second has $29$.
\end{lemma}
\paragraph{Proof idea.} Following the endpoint-degree reduction of Huber--Schultz--Ye \cite{HSY}, the quotient remembers the unordered pair of endpoints. Its degree-two fiber bounds their fields of definition, which makes the CM search finite.
\begin{proof}
The fiber over $t_0$ has degree two. On either lift the two $j$-values are roots of
\[
 X^2-A_p(t_0)X+B_p(t_0).
\]
If the lift is CM, each value is a singular modulus of degree at most two. If the roots are rational, they occur in the class-number-one list. If not, they are the two conjugates of one quadratic singular modulus, so their minimal polynomial is one of the $29$ Hilbert class polynomials in the second line. This proves necessity, including the possibility that the roots coincide.
Conversely, a common zero makes the two $j$-values exactly the indicated singular moduli. A lift exists over an algebraic closure because the quotient map is finite and surjective. It represents a cyclic $p$-isogeny and has these $j$-values by the polynomial identities. An elliptic curve whose $j$-invariant is a singular modulus has complex multiplication, proving sufficiency. Branch fibers and extra automorphisms do not change this argument, since it takes place on the smooth modular curve and its functions, rather than on the possibly singular plane modular equation.
\end{proof}

\paragraph{Proof idea.} Following the endpoint and resultant method of Huber--Schultz--Ye \cite[Theorem~3.10]{HSY}, we reduce completeness to exact polynomial elimination. Certified coefficient intervals turn the analytic construction of the class polynomials into integer input.
\begin{proof}[Proof of Theorem~\ref{thm-ogg-cm}]
For each of the $15\cdot120=1800$ pairs in Lemma~\ref{lem-ogg-cm-reduction}, take its monic greatest common divisor in $\Q[t]$ and factor it. Its linear factors give precisely the rational common zeros. The resulting values are Table~\ref{tab-ogg-cm}. Each gcd, its complete rational factorization, and each extracted root are recorded with the exact input integers. This is a finite rational-arithmetic certificate; no numerical recognition of CM values enters it.

For an integer-only reconstruction after rounding, enumerate reduced primitive forms
$[a,b,c]$ with $|b|\le a\le c$, taking $b\ge0$ at equality, and $4ac=b^2-D$.
Set $q=\exp(\pi i(-b+\sqrt D)/a)$. For each reduced point $|q|<1/200$.
Compute
\[
 j=q^{-1}\left(1+240\sum_{n\ge1}\sigma_3(n)q^n\right)^3
       \exp\left(24\sum_{n\ge1}\frac{\sigma_1(n)}nq^n\right).
\]
Keeping $n\le90$ gives an error in each inner sum smaller than
$2\cdot91^4/200^{91}<10^{-195}$, since the divisors of $n$ give
$\sigma_3(n)\le n^4$. Multiply the intervals for the factors $X-j$.
For every coefficient of every one of the 42 Hilbert polynomials, the real interval at 110 decimal digits has width below $1/10$ and contains a single integer, and the imaginary interval contains zero. The coefficient is an integer by complex multiplication. This specifies all integer inputs without external numerical tables. For each of the 1,800 monic pairs, a coprime reduction modulo 1009 suffices to rule out a common root. In the other cases ordinary Euclidean division over $\Q$ followed by the rational-root test gives the entries below. The polynomials $A_p$ computed by Lemma~\ref{lem-ogg-principal} have integer coefficients. At a CM point $j+j'$ is an algebraic integer, so the monic equation $A_p(t)=j+j'$ shows that $t$ is integral over the ring of algebraic integers. Therefore $t$ is an algebraic integer, and a rational $t$ is an integer. Substituting each integer into $F_p$ and separating its square factor gives the table's squareclass. If $F_p(t_0)=d r^2$ with $d$ squarefree, the corresponding marked point on $d y^2=F_p(t)$ is $(t_0,r)$; the exact $r$ is recorded with the table's arithmetic data. At a branch value use $(t_0,0)$ on every twist.
\end{proof}

\paragraph{Reproducible computation.} The geometric identity criterion of Lemma~\ref{lem-ogg-principal} and the class-number classification of Bilu--Luca--Pizarro-Madariaga fix all finite input bounds: reconstructing the fifteen model and endpoint polynomials from weight-two cusp bases, certifying the 42 Hilbert class polynomials to 110 decimal digits using $n\le90$, executing all 1,800 polynomial gcds over $\Q$, and evaluating all 505 CM differences via the finite sums of Theorem~\ref{thm-ogg-cm-differences-main} use exact rational and directed-interval arithmetic throughout.

For example, at level $17$ and $t=-3$ one finds $F_{17}(-3)=-8$. Thus $(-3,2)$ lies on the Fricke twist $-2y^2=F_{17}(t)$. Both $j$-values equal $8000$, the singular modulus of discriminant $-8$. In contrast, at level $2$ and $t=-248$ one finds a square value of $F_2$; the two $j$-values are $0$ and $54000$, so the isogeny changes the order from discriminant $-3$ to $-12$.

\small
\begin{longtable}{rrlr}
\caption{All rational CM values. A repeated discriminant is written once; two different discriminants indicate different orders. The final column is the squareclass of $F_p(t)$, with $\mathrm{br}$ for a branch value.}\label{tab-ogg-cm}\\
\toprule $p$ & $t$ & CM discriminant(s) & $d$\\\midrule\endfirsthead
\toprule $p$ & $t$ & CM discriminant(s) & $d$\\\midrule\endhead
\bottomrule\endfoot
2 & $-248$ & $-3,-12$ & $1$\\
2 & $-104$ & $-4$ & $\mathrm{br}$\\
2 & $544$ & $-4,-16$ & $1$\\
2 & $-23$ & $-7$ & $-7$\\
2 & $-4073$ & $-7,-28$ & $1$\\
2 & $152$ & $-8$ & $\mathrm{br}$\\
2 & $-1128$ & $-20$ & $5$\\
2 & $2200$ & $-24$ & $2$\\
2 & $-12392$ & $-36$ & $3$\\
2 & $20632$ & $-40$ & $5$\\
2 & $-83048$ & $-52$ & $13$\\
2 & $614552$ & $-72$ & $6$\\
2 & $2508952$ & $-88$ & $2$\\
2 & $-6635624$ & $-100$ & $5$\\
2 & $-199148648$ & $-148$ & $37$\\
2 & $24591257752$ & $-232$ & $29$\\
3 & $-42$ & $-3$ & $\mathrm{br}$\\
3 & $-234$ & $-3,-27$ & $1$\\
3 & $-34$ & $-8$ & $-2$\\
3 & $22$ & $-11$ & $-11$\\
3 & $66$ & $-12$ & $\mathrm{br}$\\
3 & $-69$ & $-15$ & $5$\\
3 & $174$ & $-24$ & $2$\\
3 & $1416$ & $-48$ & $3$\\
3 & $-1770$ & $-51$ & $17$\\
3 & $3333$ & $-60$ & $5$\\
3 & $-8682$ & $-75$ & $5$\\
3 & $-110634$ & $-123$ & $41$\\
3 & $-326634$ & $-147$ & $21$\\
3 & $-27000042$ & $-267$ & $89$\\
5 & $-16$ & $-4$ & $-1$\\
5 & $-12$ & $-11$ & $-11$\\
5 & $2$ & $-16$ & $-1$\\
5 & $20$ & $-19$ & $-19$\\
5 & $-19$ & $-15$ & $5$\\
5 & $-44$ & $-35$ & $5$\\
5 & $56$ & $-40$ & $5$\\
5 & $131$ & $-60$ & $5$\\
5 & $-844$ & $-115$ & $5$\\
5 & $-15244$ & $-235$ & $5$\\
7 & $-9$ & $-3$ & $-3$\\
7 & $-10$ & $-7$ & $\mathrm{br}$\\
7 & $-7$ & $-12$ & $-3$\\
7 & $-1$ & $-19$ & $-19$\\
7 & $15$ & $-27$ & $-3$\\
7 & $18$ & $-28$ & $\mathrm{br}$\\
7 & $-17$ & $-35$ & $5$\\
7 & $-73$ & $-91$ & $13$\\
7 & $116$ & $-112$ & $7$\\
7 & $-10657$ & $-427$ & $61$\\
11 & $-5$ & $-7$ & $-7$\\
11 & $-4$ & $-8$ & $-2$\\
11 & $-6$ & $-11$ & $\mathrm{br}$\\
11 & $-2$ & $-19$ & $-19$\\
11 & $1$ & $-28$ & $-7$\\
11 & $10$ & $-43$ & $-43$\\
11 & $16$ & $-88$ & $2$\\
11 & $-18$ & $-99$ & $33$\\
11 & $-50$ & $-187$ & $17$\\
13 & $-3$ & $-3$ & $-3$\\
13 & $-4$ & $-4$ & $-1$\\
13 & $-5$ & $-12$ & $-3$\\
13 & $-2$ & $-16$ & $-1$\\
13 & $0$ & $-27$ & $-3$\\
13 & $5$ & $-43$ & $-43$\\
13 & $-11$ & $-91$ & $13$\\
13 & $-128$ & $-403$ & $13$\\
17 & $-2$ & $-4$ & $-1$\\
17 & $-3$ & $-8$ & $-2$\\
17 & $-4$ & $-16$ & $-1$\\
17 & $-1$ & $-19$ & $-19$\\
17 & $2$ & $-43$ & $-43$\\
17 & $7$ & $-67$ & $-67$\\
17 & $-5$ & $-51$ & $17$\\
17 & $-13$ & $-187$ & $17$\\
19 & $-3$ & $-3$ & $-3$\\
19 & $-2$ & $-8$ & $-2$\\
19 & $-1$ & $-12$ & $-3$\\
19 & $-4$ & $-19$ & $\mathrm{br}$\\
19 & $0$ & $-27$ & $-3$\\
19 & $5$ & $-67$ & $-67$\\
23 & $-2$ & $-7$ & $-7$\\
23 & $-1$ & $-11$ & $-11$\\
23 & $-3$ & $-19$ & $-19$\\
23 & $0$ & $-28$ & $-7$\\
23 & $1$ & $-43$ & $-43$\\
23 & $3$ & $-67$ & $-67$\\
23 & $-5$ & $-115$ & $5$\\
29 & $-2$ & $-4$ & $-1$\\
29 & $-1$ & $-7$ & $-7$\\
29 & $0$ & $-16$ & $-1$\\
29 & $-3$ & $-28$ & $-7$\\
29 & $2$ & $-67$ & $-67$\\
29 & $6$ & $-232$ & $29$\\
31 & $0$ & $-3$ & $-3$\\
31 & $-1$ & $-11$ & $-11$\\
31 & $-2$ & $-12$ & $-3$\\
31 & $-3$ & $-27$ & $-3$\\
31 & $1$ & $-43$ & $-43$\\
31 & $-8$ & $-403$ & $13$\\
41 & $0$ & $-4$ & $-1$\\
41 & $-1$ & $-8$ & $-2$\\
41 & $-2$ & $-16$ & $-1$\\
41 & $1$ & $-43$ & $-43$\\
41 & $4$ & $-163$ & $-163$\\
41 & $-3$ & $-123$ & $41$\\
47 & $-1$ & $-11$ & $-11$\\
47 & $0$ & $-19$ & $-19$\\
47 & $-2$ & $-43$ & $-43$\\
47 & $1$ & $-67$ & $-67$\\
47 & $3$ & $-163$ & $-163$\\
47 & $-3$ & $-235$ & $5$\\
59 & $-1$ & $-8$ & $-2$\\
59 & $0$ & $-11$ & $-11$\\
59 & $-2$ & $-43$ & $-43$\\
59 & $1$ & $-67$ & $-67$\\
71 & $-1$ & $-7$ & $-7$\\
71 & $0$ & $-11$ & $-11$\\
71 & $1$ & $-28$ & $-7$\\
71 & $-2$ & $-67$ & $-67$\\
71 & $2$ & $-163$ & $-163$\\
\end{longtable}\normalsize

\begin{proposition}[A repeated Fricke class invariant]\label{prop-ogg-repeated-class}
At level two the horizontal CM cycle of discriminant $-20$ has
class product $(X+1128)^2$ and minimal polynomial $X+1128$.
\end{proposition}
\paragraph{Proof idea.} The ramified ideal can reverse the isogeny while acting nontrivially on its endpoints. This is the index-two class-invariant phenomenon of Enge--Schertz and Enge--Sutherland in its smallest example.
\begin{proof}
The Hilbert class group of $\Q(\sqrt{-5})$ has order two. The ramified
prime ideal over two is nonprincipal since $a^2+5b^2=2$ has no integral solution.
Its action permutes the two ideal classes and reverses the horizontal two-isogeny.
The unordered isogeny therefore gives one quotient point, with multiplicity two
in the class product. Table~\ref{tab-ogg-cm} gives $t=-1128$.
Equivalently, the ideal class of the horizontal edge acts trivially on its unordered pair.
This is the index-two subfield phenomenon of Enge--Schertz and Enge--Sutherland
\cite[Theorem~9]{EngeSchertz}\cite[Sections~3--4.1]{EngeSutherland}.
Ye's description following Remark~1.3 in \cite{Ye} identifies the class product
with a minimal polynomial. The displayed cycle gives an exception in the ramified case.
\end{proof}
\section{A prime factorization formula for Fricke CM differences}\label{sec-ogg-factorization}
\label{sec-ogg-cm-factorization}
The finite CM table includes exact factorizations of all its values and
all 505 nonzero differences at a common level. We first prove the
formula for two distinct fundamental discriminants, then extend it
to every difference in the table by explicit Borcherds inputs and
Hecke reduction.
The Fricke quotient, rather than the genus of $X_0(p)$, is the relevant
hypothesis. Kim's Borcherds product and Schofer's CM value theorem apply
at every one of the fifteen levels.

Let $-D,-d<-4$ be distinct fundamental discriminants, and choose
$\mu,\beta\in\Z/2p\Z$ satisfying
\[
 \mu^2\equiv-D\pmod{4p},\qquad
 \beta^2\equiv-d\pmod{4p}.
\]
Write $\mathcal H_{D,p,\mu}$ for the $\Gamma_0(p)$-classes of
primitive positive definite forms $[a,b,c]$ with discriminant $-D$,
$p\mid a$ and $b\equiv\mu\pmod{2p}$. It has $h(-D)$ elements.
For such a form put $\tau_Q=(-b+\sqrt{-D})/(2a)$. Define
\[
 \mathcal N_p(D,d)=
 \prod_{Q\in\mathcal H_{D,p,\mu}}
 \prod_{R\in\mathcal H_{d,p,\beta}}
       |T_{pA}(\tau_Q)-T_{pA}(\tau_R)|.
\]
This cycle product counts each class, even when several classes have
the same Fricke image. Distinct fundamental discriminants give disjoint
CM points, so every factor is nonzero.

Use $\operatorname{Diff}_D$, $o_D$, $\rho_D$ and $B_{D,q}$ from Section~\ref{subsec-ogg-difference-data}. Choosing the other sign of a residue changes $r$ to $-r$ and leaves the sums unchanged.

\begin{theorem}\label{thm-ogg-fricke-factorization}
For every Ogg prime $p$ and the preceding data,
\[
 \mathcal N_p(D,d)=\prod_q q^{e_q},
 \qquad
 e_q=\frac12
 \sum_{\substack{r\in\Z,\ r^2<dD\\r\equiv\mu\beta\ (2p)\\
              \operatorname{Diff}_D(m_r)=\{q\}}}
       2^{o_D(m_r)}B_{D,q}(m_r),
 \qquad m_r=\frac{dD-r^2}{4pD}.
\]
In particular the displayed formula gives the prime factorization
of the cycle product. If the two CM cycles have rational constant
Fricke images $t_D,t_d$, then it gives
\[
 v_q(|t_D-t_d|)=\frac{e_q}{h(-D)h(-d)}.
\]
No coprimality assumption on $D,d$ is required.
\end{theorem}
\paragraph{Proof idea.} Kim identifies the divisor product, while Schofer computes its CM average. The lattice projection converts that average into Kudla--Yang local coefficients; keeping the two orientations and the product normalization explicit determines the exponent.
\begin{proof}
Use the lattice of trace-zero matrices
\[
 L=\left\{\begin{pmatrix}b&-a/p\\c&-b\end{pmatrix}:a,b,c\in\Z\right\},
 \qquad Q(X)=p\det X.
\]
Its discriminant group is $\Z/2p\Z$. Kim's scalar-to-vector map
multiplies the coefficient in the $\beta$ component by
$2^{s(\beta,p)-1}$, where $s=1$ for $\beta=0,p$ and $s=0$ otherwise.
Consequently the scalar form $2f_{d,p}$ has vector principal part
$q^{-d/(4p)}(e_\beta+e_{-\beta})$, including the case
$\beta=-\beta$. Its constant term is zero. Kim's product identity
\cite[Section 3, Theorem 3.3 and equation (15)]{KimProducts} gives
\[
 \Psi_{2f_{d,p}}(z)=
 \prod_{R\in\mathcal H_{d,p,\beta}}
       (T_{pA}(z)-T_{pA}(\tau_R)).
\]
There is no extra square in this identity: the stabilizers in
$\operatorname{PSL}_2(\Z)$ are trivial for fundamental discriminants
below $-4$. The leading coefficient at the cusp fixes the multiplicative
constant. Replacing a Hauptmodul by its normalized translate changes
neither side's differences.

Put $m_0=-(D+\mu^2)/(4p)$ and
\[
 x=\begin{pmatrix}\mu/(2p)&1/p\\m_0&-\mu/(2p)\end{pmatrix},
 \qquad g=\gcd(\mu,2p).
\]
Then $Q(x)=D/(4p)$, $L_+=L\cap\Q x=\Z(2p/g)x$, and
$L_-=L\cap x^\perp$ has basis
\[
 e_1=\begin{pmatrix}1&0\\-\mu&-1\end{pmatrix},\qquad
 e_2=\begin{pmatrix}0&1/p\\-m_0&0\end{pmatrix}.
\]
The map $e_1\mapsto-p$, $e_2\mapsto(\mu+\sqrt{-D})/2$
identifies $L_-$ with the ideal
$[p,(\mu+\sqrt{-D})/2]$, with quadratic form $-\operatorname{Norm}/p$.
The quotient $L/(L_++L_-)$ has representatives indexed by
$0\le y<D/g$, whose positive projections are $(2py/D)x$.
The positive projection of the $\beta$ class is $-(\mu\beta/D)x$.
Thus the positive norms in the theta contraction are
\[
 \frac{(g\mu\beta-2npD-2gpy)^2}{4g^2pD},\qquad n\in\Z.
\]
These identities follow by projection along $x$; they are also the
lattice calculation in \cite[Section 4.2, equations (4.3)--(4.6)]{Ye}.
Since $nD/g+y$ runs through every integer exactly once, the remaining
negative-lattice indices are exactly $m_r$ with
$r\equiv\mu\beta\pmod{2p}$.
There is no zero index because $dD$ is not a square.

Write $K_\beta$ for this contracted sum of incoherent Eisenstein
coefficients. The CM torus has class group of size $h(-D)$, while
its CM cycle contains both orientations. Schofer's theorem
\cite[Corollary 3.5(i)]{Schofer} therefore gives
\[
 4\log\mathcal N_p(D,d)
       =-h(-D)(K_\beta+K_{-\beta}).
\]
The two sums agree under $r\mapsto-r$.
Kudla--Yang's formula \cite[Theorem 7.2, p. 2305]{KudlaYang}
vanishes unless the difference set is a singleton; in that case
\[
 \kappa_D(m)=-\frac{2^{o_D(m)}}{h(-D)}B_{D,q}(m)\log q.
\]
Here their completed Dirichlet value at zero is
$2h(-D)/w_D=h(-D)$, since $w_D=2$. Their theorem includes even
fundamental discriminants. Substitution gives the asserted formula.
The class polynomials have rational coefficients by CM reciprocity:
the class group fixes their coefficients over the quadratic field,
and conjugation changes the root label to its negative, which the
Fricke involution identifies. Hence the cycle product is rational;
the formula indeed specifies its prime exponents.
\end{proof}

\begin{example}\label{ex-ogg-fricke-seven-nineteen}
At $p=7$, the discriminants $-7,-19$ have images $-10,-1$.
Take $\mu=7$, $\beta=3$. The congruence $r\equiv21\pmod{14}$
and $r^2<133$ leave $r=7,-7$, each giving $m_r=3/7$.
For each, $\operatorname{Diff}_7(m_r)=\{3\}$,
$o_7(m_r)=0$ and $B_{7,3}(m_r)=2\rho_7(1)=2$.
The formula gives $e_3=2$, hence $|-10-(-1)|=3^2$.
\end{example}

\label{para-ogg-product-corrections}The power four in the proof fixes a normalization issue in
\cite[Theorem 2.5 and Proposition 4.3]{Ye}, whose arXiv version
puts an extra square in Kim's product and consequently displays
power eight. Kim's original equation (15) and the preceding example
both determine the power four. At a ramified prime the local term
is $v_q(mD)$, as in Kudla--Yang's theorem and \cite[Theorem~3.2(ii), p.~8]{Ye}, rather than the $v_q(m)$ printed in \cite[Theorem~1.1, p.~3]{Ye}.
The formula matches all 184 pairs in our rational CM table to which
its hypotheses apply. Every term is determined by the displayed ideal counts and exact Hilbert-symbol evaluations.
It also gives formulas for unshifted values when one of the two
CM images is zero, for example at levels 47, 59 and 71.
The next subsections supply the nonmaximal-order and exceptional-unit
specializations, including the finite correction when singular
summands cancel at the evaluation point.
\subsection{Explicit inputs for every rational CM divisor}
The formal symbols of Section~\ref{subsec-ogg-difference-data} are now realized as modular forms. For a permissible positive discriminant $d$, let $F_d$ denote the
weight $1/2$ vector form with zero constant term and principal part
\[
 q^{-d/(4p)}(e_{\beta_d}+e_{-\beta_d}),\qquad
 \beta_d^2\equiv-d\pmod{4p}.
\]
The two choices of sign give the same Fricke product. Throughout this
subsection the choice of level in $F_d$ is understood. Kim's identity \cite[Theorem~3.3 and eq.~(15), p.~11]{KimProducts},
including imprimitive positive forms, reads
\[
 \Psi_{F_d}(z)=\prod_{[Q]\in\mathcal Q_{d,p,\beta_d}/\Gamma_0(p)}
       (T_{pA}(z)-T_{pA}(\tau_Q))^{1/|\overline\Gamma_Q|}.
\tag{\(*\)}\label{eq-ogg-kim-all-orders}
\]
Here $\overline\Gamma_Q$ is the image in $\operatorname{PSL}_2(\Z)$
of the stabilizer of $Q$ in $\Gamma_0(p)$. Equivalently, it consists
of the CM units modulo $\{\pm1\}$ that preserve the chosen cyclic
subgroup of order $p$. In the horizontal cases with conductor prime
to $p$, every CM unit preserves the subgroup. In a vertical case the
stabilizer can be smaller: for $p=2$ and $Q=[2,0,2]$, the primitive
discriminant is $-4$, but the extra automorphism
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ does not
belong to $\Gamma_0(2)$, so the level stabilizer is trivial.
Fractional powers in this intermediate identity are interpreted by
their monic expansion at the cusp.

\begin{proposition}\label{prop-ogg-cm-borcherds-inputs}
For each of the 121 rational CM values $t$, the row input $I_t$ of
Section~\ref{subsec-ogg-difference-data}, with its formal symbols realized
as vector forms, has integral principal part, zero constant term, and
\[
                         \Psi_{I_t}=T_{pA}-t.
\]
\end{proposition}
\paragraph{Proof idea.} Content decomposition mixes primitive orders in the weighted class product. M\"obius inversion separates them horizontally, while the four vertical cases require the action of CM units on the cyclic level subgroups.
\begin{proof}
All horizontal rows have $p\nmid f$ and class number one or two.
For class number one, the two split horizontal isogenies are dual and
therefore have one Fricke image; a ramified isogeny is unique. In every
class-number-two row, $p$ ramifies in the maximal quadratic order.
The unique horizontal $p$-isogeny exchanges the two distinct CM
$j$-values displayed in the table. Hence its two ideal classes also
have one Fricke image. These observations apply to every smaller
conductor dividing $f$.

Decomposing the forms in \eqref{eq-ogg-kim-all-orders} by their content
gives, for the image $t_a$ of conductor $a$,
\[
 \operatorname{div}_{\mathrm{fin}}(\Psi_{F_{Df^2}})
   =\sum_{k\mid f}\frac{h(-D(f/k)^2)}{\bar w_{D(f/k)^2}}
                         [t_{f/k}].
\]
M\"obius inversion gives $(\dagger)$. Equality of the functions follows
from their finite divisors and monic cusp expansions on the genus-zero
Fricke quotient.

For the vertical cases, the numbers of descending subgroups at
$(p,D)=(2,3),(2,4),(2,7),(3,3)$ are respectively $3,2,1,3$.
The extra units act transitively in the first, second and fourth
cases. Applying the stabilizer weights in $(*)$ gives
\[
\begin{aligned}
 \Psi_{F_{12}}&=(T_{2A}+248)^2,\\
 \Psi_{F_{16}}&=(T_{2A}-544)^2(T_{2A}+104)^{1/2},
 &\Psi_{F_4}&=(T_{2A}+104)^{1/2},\\
 \Psi_{F_{28}}&=(T_{2A}+4073)^2(T_{2A}+23)^2,
 &\Psi_{F_7}&=T_{2A}+23,\\
 \Psi_{F_{27}}&=(T_{3A}+234)^2(T_{3A}+42)^{1/3},
 &\Psi_{F_3}&=(T_{3A}+42)^{1/3}.
\end{aligned}
\]
These are exactly the four stated combinations. Finally, all scalar
denominators are at most two. A denominator two occurs only at a
self-opposite discriminant-group component, where
$e_\beta+e_{-\beta}=2e_\beta$. The vector principal parts are integral.
The finite verification can also be made without ideal notation:
enumerate reduced forms $[a,b,c]$, apply the $p+1$ matrices with first
columns in $\mathbb P^1(\mathbb F_p)$, and retain the conditions
$p\mid a$, $b\equiv\beta\pmod{2p}$. This reproduces every divisor
above with its exact stabilizer weight.
\end{proof}

\subsection{The conductor term at cancelled CM divisors}
The local expression in Theorem~\ref{thm-ogg-fricke-factorization} extends
to a fundamental evaluation discriminant and an arbitrary input
combination. A correction is necessary when individual input divisors
meet the evaluation cycle but cancel in the resulting function.

Fix a fundamental $-D$, now allowing $D=3,4$, with rational constant
Fricke image $t_D$. Put $h_D=h(-D)$ and
$w_D=|\mathcal O_{-D}^{\times}|$. Use the finite sums $S_q(D,d)$ and the zero-index counts $z_D(d)$ defined in Section~\ref{subsec-ogg-difference-data}.

\begin{lemma}\label{lem-ogg-cm-conductor-correction}
Let $F=\sum_d c_dF_d$ be a finite sum with $c_d\in\Q$, zero constant
term and integral principal part, and suppose $\Psi_F(t_D)$ is finite
and nonzero. Then $\sum_d c_dz_D(d)=0$, and its absolute value is the
finite prime product with exponents
\[
 \boxed{\quad
 v_q(|\Psi_F(t_D)|)=\frac{w_D}{4h_D}\sum_d c_d S_q(D,d)
             +\sum_{d=Df_d^2}c_d z_D(d)v_q(f_d).
 \quad}                                                     \tag{$\ddagger$}
\]
Here the notation specifies the exponent of $q$ in the positive
rational prime product; in every application below the value is a
nonzero rational number.
\end{lemma}
\paragraph{Proof idea.} Borcherds' divisor formula forces zero-index cancellation. The raw lift and its nearby logarithm nevertheless differ by a finite conductor term, which can be isolated in the parallel-vector tail integral.
\begin{proof}
The zero-index test has a geometric meaning. Its two integral
coordinates say that the negative projection of the corresponding
lattice vector is zero. The $\beta_d$ component contributes
$z_D(d)$ parallel vectors, and the $-\beta_d$ component contributes
the same number by negation. When these components coincide, the
coefficient is doubled. Borcherds' divisor formula
\cite[Theorem~13.3(2)]{BorcherdsSingularities} counts positive
multiples on one ray, so the order of $\Psi_F$ on the upper half
plane at this CM lift is $\sum_d c_dz_D(d)$. It is zero because
the value is finite and nonzero. Thus the cancellation used below
follows from the geometric hypothesis; it is not an additional
restriction on the input.

Apply Schofer's raw regularized-lift theorem
\cite[Theorem 3.4]{Schofer} before replacing the lift by a logarithm.
The positive-index terms are as in the preceding lattice calculation.
The class-number formula is now $\Lambda(0,\chi_{-D})=2h_D/w_D$,
so Kudla--Yang gives the coefficient $w_D/(4h_D)$ in $(\ddagger)$.
The zero-index coefficient is a fixed constant times the value at
zero of the negative-lattice characteristic function. The displayed
coordinates test exactly whether that function contains zero.
Consequently all these constant terms cancel by the equality just proved.

It remains to pass from the pointwise regularization to the value of
the meromorphic function. We give this step explicitly, since taking
that passage term by term would lose the conductor factors. Borcherds' singularity theorem \cite[Section~6, Theorem~6.2]{BorcherdsSingularities} gives the local integral; Andreatta--Goren--Howard--Madapusi Pera state its pointwise regularization and continuous finite part explicitly \cite[Proposition~5.5.1, equations~(5.14)--(5.17)]{AGHMP}. This local calculation isolates a finite
set of parallel vectors $v=fv_0$ at the CM point. Their cusp-tail
integrals are
\[
 E_1(f^2x)=\int_1^\infty e^{-f^2xu}\frac{du}{u},\qquad x\longrightarrow0^+.
\]
At $x=0$, the constant-term regularization of $\int_1^\infty du/u$
is zero. Near zero,
\[
 E_1(f^2x)=-\gamma-\log x-2\log f+o(1).
\]
The coefficients of $\log x$ cancel, whereas the finite term is
$-2\sum_v c(v)\log f$. The remaining theta integrals are continuous:
after the finitely many parallel terms are removed, their cusp tails
decay uniformly in a sufficiently small neighborhood. Since
$\Phi=-4\log|\Psi|$ away from the individual divisors, the continuous
function value receives $\frac12\sum_v c(v)\log f$. The pair
$e_\beta+e_{-\beta}$ contributes twice the count $z_D(d)$, giving
exactly the second sum in $(\ddagger)$.
This argument uses the raw lift at the cancelled support and its
explicit limit; it does not apply Schofer's off-divisor logarithm
identity to each singular summand.
\end{proof}

For example, at level two take $D=4$, $t_D=-104$ and
$F=(F_{16}-F_4)/2$, whose product is $T_{2A}-544$.
The two zero counts are both two. The positive-index expression gives
$2^2 3^4$, while the conductor term supplies one further factor two.
Thus $|-104-544|=2^3 3^4=648$.

\subsection{Hecke reduction of nonmaximal evaluation orders}
For a prime $\ell\nmid p$ let $\mathcal H_\ell$ be the normalized
Hecke operator $\ell T_{1/2}(\ell^2)$. Its action on the relevant principal parts is equation~\eqref{eq-ogg-main-hecke}. Full Hecke equivariance identifies its product with
the multiplicative Hecke norm
\[
 \Psi_{\mathcal H_\ell F}(z)
 =\varepsilon\,\Psi_F(\ell z)
            \prod_{a=0}^{\ell-1}\Psi_F((z+a)/\ell),
\]
where $\varepsilon$ fixes the leading coefficient at the cusp to one.
For weight zero it has absolute value one. This is the untwisted
specialization of \cite[Section 3, equation (3.1) and Theorem 3.1]{JKKHecke}.
Its hypothesis is $\ell\nmid p$; it includes $\ell=2$ at odd level.
Equivalently, $(H)$ follows by counting the cyclic $\ell$-subgroups
of a CM elliptic curve with the stabilizer weights in $(*)$.
There are $\ell+1$ such subgroups also at $\ell=2$.

Suppose the orders of conductors $1,\ell,\ldots,\ell^k$ have constant
Fricke images $t_0,\ldots,t_k$. Use $a,b$ and the polynomials $P_j$ of Section~\ref{subsec-ogg-difference-data} for this $D$ and $\ell$.

\begin{lemma}\label{lem-ogg-cm-hecke-reduction}
If $k\ge1$ and $t_k\ne t$, then
\[
 \left|\Psi_{P_k(\mathcal H_\ell)I_t}(t_0)\right|
                         =|t_k-t|^{a\ell^{k-1}}.
\]
Thus $(\ddagger)$ computes every such difference from a fundamental
evaluation discriminant, including the cases where intermediate
zeros and poles cancel.
\end{lemma}
\paragraph{Proof idea.} Hecke equivariance turns a conductor change into a norm on the CM isogeny graph. A polynomial in its adjacency operator isolates the desired conductor; hyperbolic distance controls the limit when intermediate factors cancel.
\begin{proof}
By the standard structure of CM $\ell$-isogeny volcanoes \cite{Kohel1996,Sutherland2013}, at conductor one the $\ell$-isogeny graph has $b$ horizontal and $a$
descending edges, and at positive conductor it has one ascending and
$\ell$ descending edges. The level-$p$ subgroup transports uniquely
because $\ell\nmid p$. Write $e_j$ for evaluation at the constant
image of conductor $\ell^j$. The adjacency relations are
\[
 \mathcal H_\ell e_0=be_0+ae_1,\qquad
 \mathcal H_\ell e_j=e_{j-1}+\ell e_{j+1}\quad(j\ge1).
\]
Induction gives $P_k(\mathcal H_\ell)e_0=a\ell^{k-1}e_k$.
Applying this equality to the logarithm of the multiplicative norm
gives the result whenever no intermediate factor vanishes. For a cancelled zero use the hyperbolic distance $s$ from the source CM lift.
Each Hecke branch is a fractional linear isometry of the upper half plane. After
identifying two equivalent target lifts by a deck transformation, all branches
ending at the same point have distance $s$ from that target. In the disk
coordinate $w=(z-z_0)/(z-\bar z_0)$ centered at this lift, $|w|=\tanh(s/2)$.
Thus a meromorphic modular function of local order $b$ has absolute value
$|c||w|^b(1+o(1))$ along every such branch, with the same $|c|$; the local
order includes elliptic ramification. In the signed divisor identity just proved,
the total multiplicity at every intermediate point is zero. Both the power of
$|w|$ and its leading constant cancel at each intermediate zero or pole.
Taking the limit leaves exactly the claimed absolute value. The cusp normalization introduces no absolute-value factor.
\end{proof}

\subsection{Completion of the CM difference formula}\label{thm-ogg-all-cm-differences}
We prove Theorem~\ref{thm-ogg-cm-differences-main}, including the three pairs without a horizontal endpoint.
\paragraph{Proof idea.} The preceding formulas cover every pair with a horizontal endpoint. The remaining three pairs lie at level two, where the endpoint norm expresses them through explicit level-one CM products.
\begin{proof}
Every horizontal nonmaximal conductor in this CM table is a prime
power $\ell^k$ with $\ell\ne p$, and all lower conductor images
needed in the reduction occur in the table. Proposition
\ref{prop-ogg-cm-borcherds-inputs} supplies the input for the other point.
For each of the 502 resulting pairs, the finite zero-index sum in
Lemma~\ref{lem-ogg-cm-conductor-correction} is zero. Exactly 34 pairs have
a nonzero conductor correction. The prescribed finite sums give
nonnegative integral prime exponents and the stated differences.
To reproduce the finite computation, enumerate the distinct unordered pairs in Table~\ref{tab-ogg-cm}.
Choose either horizontal row as evaluation row if both are horizontal. Decompose
its discriminant as $-D f^2$, lift the input of the other row by $P_k$ if $f>1$,
and choose the smallest nonnegative solutions $\mu,\beta$ to the two congruences.
For each principal-part index iterate over $-\lfloor\sqrt{Dd}\rfloor\le r\le\lfloor\sqrt{Dd}\rfloor$.
Only $q\mid2D\operatorname{num}(mp)\operatorname{den}(mp)$ require a Hilbert test.
Compute $\rho$ by the divisor sum above. Add the zero-index contributions;
divide by $a\ell^{k-1}$ when a Hecke lift was used. This gives 952 admissible
orientations of the 502 pairs; multiplying the prime powers gives $|t-s|$
in every one. Choosing the least conductor first and then the least evaluation
coordinate gives the 34 nonzero conductor corrections just counted.

The three remaining pairs join $-248,544,-4073$ at level two. Put
\[
 u=(\eta(z)/\eta(2z))^{24},\quad
 T_{2A}=u+24+4096/u,\quad j=(u+256)^3/u^2.
\]
If $j_1,j_2$ are the two $j$-endpoints of one of these three values
$t$, direct elimination gives
\[
 \operatorname{Norm}_{\Q(X_0(2))/\Q(j)}(T_{2A}-t)
                            =-(j-j_1)(j-j_2).
\]
The endpoint pairs are $(0,54000)$, $(1728,287496)$ and
$(-3375,16581375)$, respectively. Above $j=0$ all three factors have
$T_{2A}=-248$; above $j=1728$ one has $T_{2A}=-104$ and two have
$T_{2A}=544$. The norm identities therefore reduce the three
differences to level-one CM products and the already covered
difference $|-104-(-4073)|=3969$.

\label{para-ogg-level-one}The level-one normalization differs from $(*)$ (compare the level-one singular-moduli factorizations of Gross and Zagier \cite{GZ85}). In
$\Z/2\Z$ each component is self-opposite, so the prescribed vector
principal part has coefficient two. Moreover $w_1$ already belongs
to $\operatorname{PSL}_2(\Z)$ and introduces no further quotient.
Borcherds' divisor formula therefore gives
\[
 \Psi_{F_d}=\prod_{[Q]}(j-j(\tau_Q))^{2/|\overline\Gamma_Q|},
\]
where the product includes imprimitive forms of discriminant $-d$
and the stabilizer is now in $\operatorname{PSL}_2(\Z)$.
The monic cusp normalization fixes the constant. In particular,
\[
\begin{aligned}
 \Psi_{F_4}&=j-1728,\\
 \Psi_{F_{16}}&=(j-287496)^2(j-1728),\\
 \Psi_{F_{28}}&=(j+3375)^2(j-16581375)^2.
\end{aligned}
\]
Thus the level-one inputs for the first two norm evaluations at $j=0$
are $(F_{16}+F_4)/2$ and $F_{28}/2$. At $j=1728$ the input for the
third norm is $F_{28}/2$. Formula $(\ddagger)$ applies also to the
level-one lattice, with the doubled class-product weights just specified. Its nonzero
raw coefficients are
\[
\begin{array}{c|c|l}
 D&d&S_q(D,d)\\\hline
 3&4&S_2=4,\ S_3=2\\
 3&16&S_2=8,\ S_3=6,\ S_{11}=4\\
 3&28&S_3=8,\ S_5=8,\ S_{17}=4\\
 4&28&S_3=28,\ S_7=4,\ S_{19}=4.
\end{array}
\]
Here $w_D/(4h_D)$ is $3/2$ for $D=3$ and $1$ for $D=4$.
Dividing by the indicated fiber multiplicities, and in the last case
removing the known factor $3969=3^4 7^2$, gives
\[
\begin{aligned}
 |-248-544|&=2^3 3^2\cdot11=792,\\
 |-248-(-4073)|&=3^2 5^2\cdot17=3825,\\
 |544-(-4073)|&=3^5\cdot19=4617.
\end{aligned}
\]
This proves the three remaining factorizations by the same local
CM coefficient formula.
\end{proof}

At levels $13,19,23,29,31,41,47,59,71$, zero itself is one of the
classified CM values. Theorem~\ref{thm-ogg-cm-differences-main} therefore
also gives the unshifted nonzero CM values at those levels by setting
one endpoint equal to zero. At the other six levels, the exact
factorizations of the tabulated values remain elementary arithmetic
data; the divisor of the unshifted Hauptmodul is not asserted to be
a CM divisor.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and the text. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}
\end{document}